\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Persistent complexes at fixed capacity}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Stable Universality of Persistent Complexes at Fixed Capacity},
  pdfkeywords={minimal normal supplements, symmetric commutators, noncover complexes, point stabilizers}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\ifdefined\pdfglyphtounicode
 \pdfglyphtounicode{nequal}{2260}
 \pdfglyphtounicode{nelement}{2209}
 \pdfglyphtounicode{simequal}{2245}
 \pdfglyphtounicode{parenleftBig}{0028}
 \pdfglyphtounicode{parenrightBig}{0029}
 \pdfglyphtounicode{parenleftBigg}{0028}
 \pdfglyphtounicode{parenrightBigg}{0029}
 \pdfglyphtounicode{vextendsingle}{007C}
 \pdfglyphtounicode{intersectiondisplay}{22C2}
 \pdfglyphtounicode{intersectiontext}{22C2}
 \pdfglyphtounicode{uniondisplay}{22C3}
 \pdfglyphtounicode{uniontext}{22C3}
\fi
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\widetilde H}
\newcommand{\SSym}{\mathfrak C}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\btop}{b_{\mathrm{top}}}
\newcommand{\UT}{\operatorname{UT}}
\newcommand{\NC}{\operatorname{NC}}

\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\title{Stable Universality of Persistent Complexes\\ at Fixed Capacity}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a finite transitive permutation group, take all inclusion-minimal
transitive normal subgroups. A family is a face of the persistent
complex if every nonempty finite list drawn from it, with repetitions,
has nontrivial symmetric commutator. The capacity is the minimum
number of faces covering the ground set. At each fixed capacity
$r\ge2$, every sufficiently high suspension of any finite simplicial
complex with nonempty realization occurs up to homotopy. We give
explicit bounds on the suspension exponent and the permutation degree.
The groups are supersolvable of Fitting height two, with prime
divisors $2$ and $3$, yet the complex can have arbitrary finite
abelian torsion in a single degree. Among actions with
noncontractible complex the least point stabilizer order is
$2^{r-1}$ for even $r$ and $2^r$ for odd $r$.
For $r\ge3$ we classify the complexes with stabilizer order
below $2^r$ and determine the minimum degree of each type
under this restriction.
\end{abstract}



\section{A covering number and the topology it permits}

How much of a simplicial complex can one recover from the
least number of faces needed to cover its vertices? For
the complexes arising from transitive normal subgroups,
the answer depends on the size of a point stabilizer.
At capacity three, for example, stabilizers of order less
than eight force a cone. Order eight permits a two-sphere
up to homotopy. With no bound on the stabilizer, any nonzero
finite abelian group can occur as the sole nonzero reduced
integral homology group in each sufficiently high degree.

\subsection{The full persistent complex}

Let $G$ be a finite group and $B<G$ a proper subgroup.
The coset action on $G/B$ is faithful exactly when
$\bigcap_{g\in G}gBg^{-1}=1$. Write $\M=\M(G,B)$ for the
inclusion-minimal members of
\[
              \{N\trianglelefteq G:NB=G\}.
\]
A subgroup $N$ is transitive on $G/B$ exactly when $NB=G$.
Thus $\M$ consists of the \emph{minimal normal supplements} of $B$. Minimality
refers to the supplement property among normal subgroups.
The members of $\M$ need not be minimal normal subgroups of $G$.

\Needspace{10\baselineskip}
For normal subgroups $N_1,\dots,N_k$ put
\[
 \SSym(N_1,\ldots,N_k)=
    \prod_{\pi\in S_k}[N_{\pi(1)},\ldots,N_{\pi(k)}].
\]
Brackets are left-normed, $[x,y]=x^{-1}y^{-1}xy$, and a unary
bracket is its argument. Subgroup commutators are generated
by element commutators. The product is over all permutations
of the occurrences, including repetitions. All factors are
normal, so their product is independent of the order of multiplication. It is
nontrivial exactly when at least one ordering gives a nontrivial bracket.

A subset $S\subseteq\M$ is \emph{persistent} if every nonempty
finite list of members of $S$ has nontrivial $\SSym$. The empty
family satisfies this condition. Write
\begin{equation}\label{def}
 \PP(G,B)=\{S\subseteq\M:S\text{ is persistent}\},\qquad
 \rho(G,B)=\min\{k:\M=S_1\cup\cdots\cup S_k,\ S_i\in\PP(G,B)\}.
\end{equation}
We call $\rho$ the \emph{capacity} and set it equal to infinity if there is no cover. At finite
capacity every member of $\M$ is a vertex. Throughout, the
\emph{full} complex means that we use all of $\M$, with
no prior choice of a subset of supplements.

For a finite complex $K$, write $|K|$ for its realization
and $\Sigma$ for unreduced suspension, with $\Sigma^0$ the
identity. The word \emph{stable} refers to ordinary homotopy
equivalence after sufficiently many suspensions. The action
may depend on both the capacity and the suspension exponent.
In particular there is no filtration parameter in the definition
of persistence.

\subsection{Results}

\begin{mainA}[All sufficiently high suspensions]
Let $\Delta$ be a finite simplicial complex with
$|\Delta|\ne\varnothing$. There are integers $s_0\ge0$ and
$a_0>0$, depending only on $\Delta$, with the following
property. For every integer $r\ge2$ and every integer
\begin{equation}\label{bound}
               h\ge s_0+r-2+(r\bmod 2)
\end{equation}
there is a finite faithful transitive action on $G/B$ such that
\[
       \rho(G,B)=r,\qquad |\PP(G,B)|\simeq\Sigma^h|\Delta|.
\]
The group $G$ is supersolvable of Fitting height two, with
prime divisors exactly $2,3$. Its stabilizer $B$ is elementary
abelian of exponent two. The degree is at most
$2\cdot 3^{a_0+h-s_0+2}$.
\end{mainA}

We give an explicit choice of $s_0,a_0$ in
Section~\ref{graph}. For fixed $r$ the suspension threshold
grows at most linearly in the total number of vertices and
minimal nonfaces. At the first exponent in \eqref{bound} our
degrees are $2\cdot3^{a_0+r-2}$ for even $r$ and
$2\cdot3^{a_0+r}$ for odd $r$. These are construction costs.
No optimality of the threshold or the degree is asserted.

\begin{corollary}\label{torsion}
Fix $r\ge2$ and a nonzero finite abelian group $M$.
For every sufficiently large integer $n$ there is an action as
in Theorem~A with capacity $r$ and
\[
       \HH_i(\PP(G,B);\Z)\cong
                 \begin{cases}M&i=n,\\0&i\ne n.\end{cases}
\]
In particular the primes in the torsion need not divide $|G|$.
\end{corollary}
\begin{proof}
Decompose $M$ into cyclic summands. For a summand of order
$b$ take a mapping cone of a degree-$b$ map of circles.
Its reduced cellular complex is $\Z\xrightarrow{b}\Z$
in degrees two and one. A finite simplicial model uses
a $3b$-cycle $(x_i)$ mapping to a triangle boundary $(y_i)$
by reduction of indices modulo three. Triangulate each strip
of the mapping cylinder by $x_i x_{i+1} y_{i+1}$ and
$x_i y_i y_{i+1}$, then cone off the $x$-cycle.
Wedge these models at their cone vertices to obtain $\Delta$.
For $n\ge s_0+r-1+(r\bmod 2)$, apply Theorem~A with $h=n-1$
and use the suspension isomorphism.
\end{proof}

\Needspace{14\baselineskip}
There is a different extremal question in which only
noncontractibility is required. Write $\btop(r)$ for the
minimum $|B|$ over finite faithful transitive actions of
capacity $r$ whose full persistent complex is noncontractible.

\begin{mainB}[Minimum stabilizer order]
For every integer $r\ge2$,
\begin{equation}\label{min}
             \btop(r)=
             \begin{cases}
               2^{r-1}&r\text{ even},\\
               2^r&r\text{ odd}.
             \end{cases}
\end{equation}
Supersolvable groups of Fitting height two with prime divisors
$2,3$ attain these minima, with complexes homotopy equivalent
to $S^{r-2}$ and $S^{r-1}$, respectively. At capacity
$r\ge3$ with $|B|<2^r$, the full complex is
a cone unless $r$ is even and it is isomorphic to the
following complex. Its vertices are the odd subsets of
$\{1,\ldots,r\}$, and a nonempty family is a face exactly
when its members have a common element.
\end{mainB}

The minimum in \eqref{min} requires only noncontractibility.
Theorem~\ref{rigidity} describes all combinatorial types below
the strict threshold for $r\ge3$. Each has $2^{c(r-1)}$
vertices for some integer $c\ge1$. Among actions in this
range the least permutation degree for that type is
$2^c3^r$ (Corollary~\ref{typedegree}).
Example~\ref{outside} shows why the range matters.

\subsection{Context and method}

Symmetric commutators are studied by Li and Wu \cite{LW}.
The quantification over repeated inputs is related to the
extended commutator of Aichinger and Mudrinski
\cite[Eq.~(9.1)]{AM}. In projection compatibility the
persistent families and their covering number occur in the
criterion for uniform tests \cite[Theorem~A and Section~3]{Li}.
For a fixed faithful action the admissible test arities
there are the integers $k$ with $2\le k<\rho$. The parity
action, the sign blocks and the minimum degree $2\cdot3^r$
at finite capacity $r\ge3$ are treated in
\cite[Theorems~4.1, 5.1 and B]{Li}.

Two related questions concern low-dimensional homology
\cite{LiTop} and the set of capacities for a prescribed
stabilizer \cite{LiSpec}. Here we prescribe the capacity
and ask which homotopy types occur in high dimensions.
For the lower bound in Theorem~B the decisive step is
to control facets outside a minimum cover. We give the
arguments for both the realization and the lower bound in full.

The construction uses two complexes. In Section~\ref{blocks}
the vertices are all the minimal normal supplements.
Section~\ref{graph} realizes the noncover complex of an
incidence graph, with extra points accounted for by an explicit
collapse. In Section~\ref{amplification} we pass to the nerve
on matrix blocks. Two affine slices let us change the capacity
and the suspension exponent separately. Section~\ref{cost}
returns to arbitrary finite groups.

\section{All supplements in a binary sign action}\label{blocks}

Write $[m]=\{1,\ldots,m\}$ and, for a set $U$, write $2^U$ for the simplex consisting of all
subsets of $U$. We will realize a union of such simplices by
prescribing where a binary vector acts nontrivially.

\subsection{The data}

Let $T$ be a finite-dimensional vector space over $\F_2$,
let $0\ne\lambda\in T^*$, and take a finite nonempty indexed family
of nonzero subspaces $Z_j\le T^*$, $j\in O$, with
$\sum_j Z_j=T^*$. Define
\begin{equation}\label{slices}
 X_e=\{x\in T:\lambda(x)=e\}\quad(e=0,1),\qquad
 F_j=\{x\in X_1:\exists\,\chi\in Z_j,\ \chi(x)=1\}.
\end{equation}
Say that $x\in T$ is \emph{active} at $j$ if some member
of $Z_j$ takes value one on $x$. The sets $F_j$ cover $X_1$
since the spaces span $T^*$. Every $F_j$ is nonempty as
$X_1$ spans $T$. Write $\ell_j=\dim Z_j$.

\Needspace{15\baselineskip}
\begin{proposition}[Block realization]\label{model}
There is a faithful action of
\[
      G=P\rtimes T,\qquad
      P=\prod_{j\in O}\UT_{1+\ell_j}(\F_3),\qquad
      B=\ker\lambda\le T
\]
on $G/B$ for which the bijection
$x\mapsto N_x=P\rtimes\langle x\rangle$ from $X_1$ onto
$\M(G,B)$ identifies
\begin{equation}\label{full}
     \PP(G,B)=\bigcup_{j\in O}2^{F_j},\qquad
     \rho(G,B)=\min\{|J|:J\subseteq O,\
                             \lambda\in\textstyle\sum_{j\in J} Z_j\}.
\end{equation}
The group is supersolvable of Fitting height two and
\begin{equation}\label{degree}
             [G:B]=2\cdot3^a,\qquad
                a=\sum_{j\in O}\binom{\ell_j+1}{2}.
\end{equation}
\end{proposition}

\begin{proof}
We adapt the signs in \cite[proof of Theorem~5.1]{Li},
allowing arbitrary subspaces and overlaps between blocks.
For a block of length $\ell$, choose a basis
$\chi_1,\ldots,\chi_\ell$ of its space $Z_j$. Let $t\in T$
act on the upper unitriangular matrices by conjugation by
the diagonal matrix with entries
\[
   1,\quad (-1)^{\chi_1(t)},\quad
   (-1)^{\chi_1(t)+\chi_2(t)},\quad\ldots,\quad
   (-1)^{\chi_1(t)+\cdots+\chi_\ell(t)} .
\]
The simple root groups in positions $(i,i+1)$ detect all
basis characters. Thus $T$ acts faithfully on $P$. A normal
subgroup of $G$ inside $B$ centralizes $P$, since their
commutator belongs to their trivial intersection. This
proves faithfulness on $G/B$.

If $N$ is a normal supplement then $G/N$ is an image of $B$,
hence a $2$-group. It follows that $P\le N$. The minimal
subspaces supplementing a hyperplane are precisely the
lines outside it, each with a unique nonzero vector in
$X_1$. This proves the asserted bijection.

\emph{Deletion.} For normal subgroups $U,V$ one has $[U,V]\le U\cap V$.
It follows by monotonicity that deleting an entry from a
left-normed bracket of length at least two can only enlarge
it. The same holds for $\SSym$, since deleting an occurrence
from a permutation produces an ordering of the shorter list.

\emph{One common active block.} Suppose that a nonempty list is drawn from $F_j$. In the
chosen block write $X_{ab}(u)=1+uE_{ab}$. The characters
on the first row $X_{1b}$, $2\le b\le\ell+1$, are the
successive prefix sums of the basis. They again form a basis.
Assign each occurrence $x$ to a position $b$ where it acts
by inversion. Start with $X_{12}(1)$. At each position
commute successively with all assigned elements $x\in N_x$.
For each such $x$ we have
$[X_{1b}(u),x]=X_{1b}(-2u)$, which is nontrivial whenever
$u\ne0$ in $\F_3$. Move along the row by
\[
         [X_{1b}(u),X_{b,b+1}(1)]=X_{1,b+1}(u).
\]
The initial element and all the elements used for these moves
belong to every $N_x$. Assign them any label in the list.
This exhibits a nontrivial bracket with extra occurrences.
Deleting the extra occurrences at the subgroup level gives
a nontrivial factor of the required symmetric commutator.

\emph{No common active block.} If $S$ lies in no $F_j$, choose in each block
an inactive $x_j\in S$. Project to $P_j\rtimes T$ retaining
that block. The image $L_j$ of $N_{x_j}$ is
$P_j\times\langle x_j\rangle$, nilpotent of class at most
$\ell_j$. Indeed, if $U_a$ consists of matrices in $P_j$
whose first $a-1$ superdiagonals vanish, matrix multiplication
gives $[U_a,U_b]\le U_{a+b}$. In any ordering the first occurrence
of $x_j$ puts the bracket inside $L_j$. Each further occurrence
advances its lower central series by one step. Intervening
entries preserve the current term since it is characteristic
in the normal subgroup $L_j$. Repeating every member of $S$
$1+\max_j\ell_j$ times therefore kills every ordering in
every projection. The projections separate elements of $G$.
This proves the first formula in \eqref{full}.

A face cover can be enlarged to a cover by the $F_j$.
A vector of $X_1$ missed by the selected blocks is precisely
a vector annihilated by their sum on which $\lambda$ is one.
Linear duality gives the second formula. Finally, ordering
the root groups by decreasing distance from the diagonal
gives a series normal in $G$ with factors of order three.
Conjugating a root by $P$ changes it only by higher roots,
and the signs preserve each root group. Lift a full flag of
$T$ above $P$ to finish the series. The group is
nilpotent-by-abelian and is not nilpotent, since the
$2$-group $T$ acts nontrivially on the $3$-group $P$.
Counting strict upper entries gives \eqref{degree}.
\end{proof}

\subsection{Prescribing inactive affine flats}

\begin{corollary}\label{flats}
Suppose $\mathcal A$ is a finite nonempty family of nonempty
proper affine flats in $X_1$ such that
$\bigcap_{A\in\mathcal A}\Span_{\F_2}(A)=0$ in $T$.
There is an action as above with
\[
         \PP=\bigcup_{A\in\mathcal A}2^{X_1\setminus A}.
\]
Its capacity is the least number of flats in $\mathcal A$
with empty intersection.
\end{corollary}
\begin{proof}
For $A=x_0+U$ with $U\le\ker\lambda$ one has
$\Span(A)=\langle x_0\rangle\oplus U$, so
$\Span(A)\cap X_1=A$. Take $Z_A$ to be the annihilator of
$\Span(A)$ in $T^*$. These spaces span $T^*$ by assumption.
Apply Proposition~\ref{model} and take complements.
\end{proof}

\begin{example}\label{four}
Let $X_1$ have four points and take all four singleton flats.
The full complex consists of all proper subsets of $X_1$.
Thus it is a two-sphere at capacity two. Its four vertices
are supplements. The four blocks happen to have the same
count here, but in general the two counts differ.
\end{example}

\section{A capacity-two model from minimal nonfaces}\label{graph}

Our first step preserves the input topology up to a known
number of suspensions. The second step, in
Section~\ref{amplification}, will prescribe the capacity.
We arrange an extra condition now, namely that one vector in
$X_0$ be active at every block.

\subsection{A suspension calculation}

Write $*$ for simplicial join on disjoint ground sets.
The join unit is $2^\varnothing=\{\varnothing\}$.
Write $\partial 2^W$ for the complex of proper subsets of $W$.
An elementary collapse removes a face and its unique strict
coface, preserving homotopy type.

\begin{lemma}[A collapse onto a join]\label{intersection}
Let $K_j$ be subcomplexes on a common finite ground set $V$,
indexed by a nonempty finite set $W$ disjoint from $V$.
If $K=\bigcap_{j\in W}K_j$ has nonempty realization, then
\[
 U=\bigcup_{j\in W}\left(K_j*2^{W\setminus\{j\}}\right)
       \quad\text{collapses onto}\quad K*\partial 2^W.
\]
Consequently $|U|\simeq\Sigma^{|W|-1}|K|$.
\end{lemma}
\begin{proof}
Write each face of $U$ as $\sigma\cup\tau$ with
$\sigma\subseteq V$ and $\tau\subseteq W$. It belongs to $U$
exactly when some $j\notin\tau$ satisfies $\sigma\in K_j$.
If $\sigma\in K$, precisely the proper subsets $\tau$ occur.
We keep all these faces.

Process the remaining $\sigma$ in decreasing order of size.
For each such $\sigma$ fix $i$ with $\sigma\notin K_i$.
The witness $j$ above is different from $i$, so toggling $i$
preserves membership in $U$. For every $\tau$ with $i\notin\tau$
and $\sigma\cup\tau\in U$, remove the pair
\[
              \sigma\cup\tau,\quad \sigma\cup\tau\cup\{i\}
\]
in decreasing order of $|\tau|$. Any coface with a larger
$V$-part has already been removed, as that part cannot belong
to $K$. Any coface with another new element of $W$ has also
been removed, paired with or without $i$. Hence the upper
face displayed is the only remaining strict coface.
This proves the collapse. For $|W|=1$ the join is $K$,
and otherwise $|\partial 2^W|$ is a sphere of dimension $|W|-2$.
\end{proof}

For a graph $\Gamma$ on $Y$ its noncover complex is
$\NC(\Gamma)=\bigcup_{e\in E(\Gamma)}2^{Y\setminus e}$.
Its faces are the sets missing both endpoints of some edge.
Equivalently it is the combinatorial Alexander dual of the
independence complex, relative to $Y$ \cite{KK}.

Choose a ground set $V$ for $\Delta$ as follows. Use its
actual vertices unless it is a simplex. In that case include
one extra label whose singleton is not a face. Such a label,
called a ghost, does not change the realization. Let
$E_j$, $j\in W$, be all minimal nonfaces in $V$. Now
$W\ne\varnothing$. Form the bipartite incidence graph
$\Gamma$ on $V\sqcup W$ with edges $\{i,j\}$ for $i\in E_j$.
For $K_j=\{S\subseteq V:E_j\not\subseteq S\}$ the intersection
is $\Delta$. Grouping the missed edges by their endpoint
in $W$ gives
\begin{equation}\label{graphformula}
 \NC(\Gamma)=\bigcup_{j\in W}K_j*2^{W\setminus\{j\}},
 \qquad |\NC(\Gamma)|\simeq\Sigma^{|W|-1}|\Delta|.
\end{equation}
The facets of the Alexander dual of $\Delta$ on $V$ are
$V\setminus E_j$. Joining each such facet to the labels
outside it gives exactly $\Gamma$. This is the bipartite
construction of \cite[Proposition~6.2]{NR}, retaining
all ground labels, including any ghosts in the dual. The formula of
\cite[Corollary~4.11]{Tsukuda} concerns the independence
complex of this graph. In general, taking combinatorial
Alexander duals on a fixed set need not preserve homotopy
equivalences \cite[Example~2.3]{MR}. Lemma~\ref{intersection}
works directly with noncovers.

\subsection{Embedding and counting the blocks}

Write
\[
 v=|V|,\qquad q=|W|,\qquad L=\sum_{j\in W}|E_j|.
\]
Choose $d$ least such that $N=2^d\ge v+\max(q,2)$.
There will be $p=N-v-q$ unused points. Define
\begin{equation}\label{parameters}
       s_0=N-v-1,\qquad
       a_0=L\binom d2+p\binom{d+1}{2}.
\end{equation}
In particular $d\ge2$ and $N<2(v+\max(q,2))$.

\begin{proposition}\label{base}
There is a model of Proposition~\ref{model} with capacity
two, $|B|=2^d$, degree $2\cdot3^{a_0}$ and
$|\PP|\simeq\Sigma^{s_0}|\Delta|$. Its zero slice $X_0$
contains a vector active at every block.
\end{proposition}
\begin{proof}
Use $T=\F_2^{d+1}$ with a nonzero functional $\lambda$.
Fix $0\ne w\in X_0$. Translation by $w$ pairs the $N$ points
of $X_1$. Place the labels of $V\sqcup W$ injectively in
$X_1$ so that no edge of $\Gamma$ is a pair. To do this
pair within each of $V,W$ as far as possible. Use unused
points for any single labels left over. The only shortage
occurs if both sizes are odd and $p=0$. Then $q\ge2$.
There is a nonincident pair $i\in V$, $j\in W$ since the
distinct minimal nonfaces form an antichain and cannot
all equal $V$. Pair $i$ with $j$ first and pair the rest
within the two parts. This gives the required placement.

Take as inactive flats each graph edge, which is a binary
affine line in $X_1$, and the singleton at each unused point. The span of a singleton contains
no nonzero member of $X_0$. The span of an edge $\{x,y\}$
meets $X_0$ in $\{0,x+y\}$. The placement therefore keeps
$w$ out of every span.

We verify the intersection hypothesis of
Corollary~\ref{flats}. If $p>0$, an unused singleton and
any edge have disjoint flats and their spans meet trivially.
If $p=0$, then $q\ge2$ and every $E_j$ has at least two
elements, as no ghost was used in this case. Two different
edges sharing $j$ have spans intersecting in precisely
$\langle j\rangle$, where we identify a label with its
placed point. An edge at another label of $W$ has span
missing $j$. Moreover two disjoint edges exist by choosing
distinct endpoints in $V$ for two distinct labels of $W$.
In both cases all spans intersect trivially and the least
number of flats with empty intersection is two.

Thus the corollary applies. The block lengths are $d-1$
on edges and $d$ on unused points, proving the formula
for $a_0$. Let $U$ be the set of unused points.
In the union in \eqref{graphformula} replace $W$ by $W\sqcup U$
and set $K_j=2^V$ for $j\in U$. Indeed the term for $j\in U$
allows exactly the subsets missing that point. This enlarged
union is the full complex of the action. By
Lemma~\ref{intersection} it collapses onto
\[
                    \Delta*\partial 2^{W\sqcup U}.
\]
The suspension exponent is $q+p-1=s_0$.
\end{proof}

\Needspace{13\baselineskip}
\begin{example}[A torsion class]\label{rp}
Take the six-vertex triangulation of the real projective
plane with triangles
\[
       123,\ 124,\ 135,\ 146,\ 156,\ 236,\ 245,\ 256,\ 345,\ 346 .
\]
Every edge occurs twice and every vertex link is a pentagon.
The surface is connected with Euler characteristic one.
The ten missing triangles are all the minimal nonfaces
(as can also be checked on the fifteen four-subsets).
The complements of the listed triangles are exactly the
missing ones. Thus the incidence graph is the graph of
\cite[Theorem~3.2 and Fig.~1]{Jonsson} under the relabeling
$(0,1,2,3,4,5)\mapsto(1,2,3,6,4,5)$.
Its independence complex realizes a single suspension up to
homotopy. The noncover complex used here has a different shift.
We have $v=6$, $q=10$, $L=30$, $d=4$ and $p=0$.
The action has $16$ minimal normal supplements and $30$
blocks. The full complex is homotopy equivalent to
$\Sigma^9\mathbb{RP}^2$ and its only nonzero reduced
integral homology is $\Z/2$ in degree ten.
\end{example}

\section{Changing the capacity and the suspension exponent}\label{amplification}

In this section the labels of a nerve are blocks. A face in
that nerve requires a single vector active at all its labels.
In contrast, a face of $\PP$ requires a single block active
on all its vectors.

\subsection{Two slices of activity}

For the data in Section~\ref{blocks} put
\[
 D_e=\{J\subseteq O:\text{some }x\in X_e
                  \text{ is active at all }j\in J\},
                  \qquad e\in\{0,1\}.
\]
Write $D=D_1$, $E=D_0$. By \eqref{full}, $D$ is the nerve
of the cover by the simplices $2^{F_j}$. Nonempty geometric
intersections are simplices, so the nerve lemma, or Dowker's
theorem \cite[Theorem~4.4]{Barmak}, gives $|D|\simeq|\PP|$.
Only $X_1$ indexes supplements. We keep $E$ because
it determines part of the new nerve when we change $\lambda$.
The condition obtained in Proposition~\ref{base} is
$E=2^O$.

\begin{lemma}[Composition]\label{composition}
Take two models with disjoint block sets. On the direct
sum of their binary spaces pull back all the old block
spaces from their respective summands and add the two
defining functionals. If the two models have capacities
$r_1,r_2$ and nerve pairs $(D^{(i)},E^{(i)})$, then the
combined model has capacity $r_1+r_2$ and
\begin{align}
 D'&=(D^{(1)}*E^{(2)})\cup(E^{(1)}*D^{(2)}),\label{comp}\\
 E'&=(E^{(1)}*E^{(2)})\cup(D^{(1)}*D^{(2)}).
 \label{compzero}
\end{align}
The exponents $a$ in \eqref{degree} add.
\end{lemma}
\begin{proof}
The pulled-back spaces span the full dual. A selected sum
of spaces contains the combined functional if and only if
both projections contain the respective functionals, giving
additivity by \eqref{full}. The two vector components have
opposite parities for $D'$ and equal parities for $E'$.
Their activities can be chosen independently subject to this
condition. The degree assertion follows from the list of
block lengths.
\end{proof}

\subsection{Three changes of the binary model}

We use the following gluing fact twice. The union of two
contractible finite subcomplexes with nonempty geometric
intersection has the homotopy type of the unreduced suspension
of their intersection \cite[Lemma~6.3]{NR}. Indeed, for
$C=A\cap B$ one has
\[
 A\cup B\simeq B/C\simeq B\cup_C\operatorname{Cone}(C)
                  \simeq\operatorname{Cone}(C)/C\cong\Sigma C.
\]
Collapse $A$, the cone, and $B$, respectively, using
\cite[Proposition~0.17]{Hatcher}. No connectedness is needed.

Here a scalar block means a one-dimensional character space.
Each such new block increases $a$ by one. We first make a
change which does not use the composition of
Lemma~\ref{composition}.

\begin{lemma}[Prescribing a suspension]\label{same}
Let $m\ge1$, and let $J$ be a set of $m+1$ new labels.
Using $m$ new coordinates and one scalar block per label in $J$,
one obtains $D'=D*\partial 2^J$. The other parameters satisfy
\[
  (E',\rho')=
  \begin{cases}
    (E*2^J,\ \min\{\rho,m+1\}) & m\text{ odd},\\
    (E*\partial 2^J,\ \rho)   & m\text{ even}.
  \end{cases}
\]
In particular the new full complex realizes $\Sigma^m|\PP|$
up to homotopy.
\end{lemma}
\begin{proof}
Extend $\lambda$ and all old characters by zero on the new
coordinates $t_1,\ldots,t_m$. For $\delta=m\bmod 2$, take
the new characters
\[
        t_1,\ \ldots,\ t_m,\qquad
                   \delta\lambda+t_1+\cdots+t_m.
\]
For each fixed old vector in $X_e$, the new values run through
all strings of length $m+1$ with sum $\delta e$ in $\F_2$.
Every proper subset of $J$ can be active. All of $J$ can be
active precisely when $\delta e=(m+1)\bmod 2$, which occurs
only for odd $m$ on the zero slice. This gives the joins.
The boundary of the simplex on $J$ realizes $S^{m-1}$.

To represent $\lambda$ as a sum of old and new characters,
the terms on the new coordinates must cancel. This requires
either no new characters or all $m+1$ of them. Their sum is
$\delta\lambda$, giving the stated capacities by \eqref{full}.
\end{proof}

\begin{lemma}[Even increase]\label{even}
If $E=2^O$, one can increase the capacity by two and
suspend twice using two new binary coordinates and two
scalar blocks. The new zero-slice nerve is full.
\end{lemma}
\begin{proof}
Compose with the two coordinate characters on $\F_2^2$,
taking their sum as the defining functional. This model has
capacity two, one-slice nerve the boundary of an edge, and
full zero-slice nerve. In \eqref{comp} the two pieces are
contractible with intersection $D*\partial 2^{[2]}$.
Suspending that intersection gives the assertion.
Equation \eqref{compzero} gives fullness.
\end{proof}

A single new coordinate with that coordinate as defining
functional would make the new one-slice nerve a simplex
when $E$ is full. To raise the capacity by one and retain
topological information requires a different choice.

\begin{lemma}[Odd increase]\label{odd}
Compose with the characters $z,y,y+z$ on $\F_2^2$ and
defining functional $z$. The capacity increases by one
and the degree is multiplied by $27$. If $E=2^O$, the
resulting complex is homotopy equivalent to $\Sigma^2|\PP|$.
\end{lemma}
\begin{proof}
Call the three labels $c,a,b$ in the order given.
The character at $c$ covers the one slice. The possible
one-slice supports are $\{c,a\}$ and $\{c,b\}$, giving
a path $L$ with midpoint $c$. The zero-slice nerve is the
edge $2^{\{a,b\}}$. Hence
\begin{equation}\label{path}
       D'=(E*L)\cup(D*2^{\{a,b\}}),\qquad
       (E*L)\cap(D*2^{\{a,b\}})=(E\cap D)*\partial 2^{\{a,b\}} .
\end{equation}
Both pieces are cones. If $E$ is full their intersection
realizes the suspension of $|D|$. This proves the homotopy
claim. The other statements follow from
Lemma~\ref{composition}. The new zero-slice nerve cannot
be full, since $z,y,y+z$ are never all one.
\end{proof}

\begin{remark}[Cost within the composition construction]
Suppose $E$ is full and the model being added in
Lemma~\ref{composition} has capacity one. If it has at most
two blocks, one covers its entire one slice, and the other,
if present, is active somewhere on that slice. Its one-slice
nerve is full. Equation~\eqref{comp} then makes $D'$ full.
Consequently any such addition with noncontractible output
requires at least three blocks and a degree multiplier of at
least $27$. Lemma~\ref{odd} attains this bound, for instance
on inputs with nonzero reduced integral homology. The bound
concerns independent additions in Lemma~\ref{composition}.
\end{remark}

\subsection{Prescribing both integers}

\begin{proof}[Proof of Theorem A]
Start from Proposition~\ref{base}. Put
\[
 \eps=r\bmod 2,\qquad u=r-2-\eps,\qquad
                  j=h-s_0-u-2\eps .
\]
Then $u$ is even and nonnegative, and $j\ge0$ by
\eqref{bound}. The parity of $j$ determines where to
insert the additional suspensions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item If $j$ is odd, apply Lemma~\ref{same} with $m=j$
while the capacity is two. It stays two, and $E$ stays full.
\item Apply Lemma~\ref{even} exactly $u/2$ times, preserving
fullness of $E$. If $\eps=1$, apply Lemma~\ref{odd} once.
This is the last step that requires $E$ to be full.
\item If $j>0$ is even, apply Lemma~\ref{same} with $m=j$
now. It preserves any capacity and makes no assumption on $E$.
For $j=0$ no extra suspension is needed.
\end{enumerate}

The final capacity is $2+u+\eps=r$ and the suspension
exponent is $s_0+j+u+2\eps=h$. Each added binary coordinate
doubles the stabilizer order. Counting these coordinates
and the scalar blocks separately gives
\begin{equation}\label{realcost}
        |B|=2^{d+h-s_0},\qquad
        [G:B]=2\cdot 3^{a_0+h-s_0+\mathbf{1}_{j>0}+\eps}.
\end{equation}
Indeed the numbers of blocks used for the extra suspensions, the even increases and the odd increase are
$j+\mathbf{1}_{j>0}$, $u$ and $3\eps$. Since $\mathbf{1}_{j>0}+\eps\le2$,
this gives the stated bound. At the threshold $j=0$ and
the two degree formulas in the introduction follow.
Proposition~\ref{model} applies to each final list of blocks,
so all claims concern the full complex of a faithful action.
\end{proof}

\Needspace{14\baselineskip}
For the projective plane in Example~\ref{rp}, the first
exponent at capacities three and four is eleven. The only
nonzero reduced integral homology is then $\Z/2$ in degree
twelve. The table also shows the effect of choosing $j=2$
in the same construction. The final column gives the
exponent in the degree $2\cdot3^a$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Capacity $r$ & Suspensions $h$ & Extra suspensions $j$ & $|B|$ & $a$ \\
\midrule
2 & 9  & 0 & 16  & 180\\
3 & 11 & 0 & 64  & 183\\
4 & 11 & 0 & 64  & 182\\
3 & 13 & 2 & 256 & 186\\
4 & 13 & 2 & 256 & 185\\
\bottomrule
\end{tabular}
\end{center}

\section{The least stabilizer order for noncontractibility}\label{cost}

We now allow arbitrary finite acting groups. The issue is to
control all facets, including those outside a minimum cover.

\subsection{From persistent facets to normal subgroups}

For $Z\trianglelefteq G$ put
$F(Z)=\{N\in\M:N\nleq Z\}$. Given finitely many normal
subgroups $Z_i$ of $G$, consider $K=\bigcup_i 2^{F(Z_i)}$
and its minimum face-cover size on $\M$. For any set $I$
of indices,
\begin{equation}\label{feasible}
        \bigcup_{i\in I} F(Z_i)=\M
      \quad\Longleftrightarrow\quad
        \left(\bigcap_{i\in I}Z_i\right)B\ne G ,
\end{equation}
since every normal supplement contains a minimal one.
This also explains the connection with the Helly dimension
of finite groups \cite[Section~2]{DS}. For a minimum cover
$Z_1,\ldots,Z_r$ with $r\ge2$, choose
$g\in G\setminus(\bigcap_i Z_i)B$. The sets $B\cap gZ_i$ are
cosets in $B$ with empty intersection. Every proper subfamily
has nonempty intersection by \eqref{feasible} and normality.
The coset bound $r\le1+\log_2|B|$ already gives
$|B|\ge2^{r-1}$. Our argument below records exactly which
factors can occur in this order and controls all the other
facets as well.

\begin{lemma}\label{facets}
For every facet $F$ of $\PP(G,B)$ there is a normal subgroup
$Z_F$ with $F=F(Z_F)$.
\end{lemma}
\begin{proof}
At finite capacity this is the group case of \cite[Proposition~4.1]{LiTop} and
also follows from the chain description in
\cite[Theorem~3.2]{Li}. We give a direct argument.
Take $Z_F=\prod_{N\in\M\setminus F} N$. Every member outside $F$ lies in $Z_F$. If the product is empty the assertion follows
since $1$ is not a supplement. Otherwise suppose
$M\in F$ satisfies $M\le Z_F$ and put $t=|\M\setminus F|$.
For each outside $N$, choose a list from $F\cup\{N\}$
with trivial symmetric commutator, using maximality of $F$.
Take $b\ge1$ bounding all multiplicities in all these lists.

Start with $b$ copies of each member of $F$ and another $bt$
copies of $M$. The symmetric commutator is nontrivial.
Replace the latter copies by $Z_F$, enlarging the result
weakly. For normal subgroups commutation distributes over
products by $[UV,W]=[U,W][V,W]$ and its second-variable
counterpart. Expanding each ordering, every resulting term
uses at least $b$ copies of some outside $N$. By deletion
it is trivial, since it contains the chosen witness list
for $F\cup\{N\}$ up to permutation. This is a contradiction.
\end{proof}

\subsection{Rigidity below the order threshold}

\begin{theorem}\label{rigidity}
Suppose $K=\bigcup_i 2^{F(Z_i)}$ has finite cover size $r\ge3$
and $|B|<2^r$. Then $B\cong\F_2^{r-1}$. There exist $c\ge1$
and $0\ne\eta\in\F_2^c$ for which the vertices and all
distinct facets of $K$ can be written
\begin{equation}\label{tuple}
  \M=\left\{(u_1,\ldots,u_r)\in(\F_2^c)^r:
                           \sum_i u_i=\eta\right\},\qquad
  F_i=\{u:u_i\ne0\}\quad(1\le i\le r).
\end{equation}
For $c=1$ and even $r$, $|K|\simeq S^{r-2}$.
In every other case $K$ is a cone. All the complexes in
\eqref{tuple} occur as full persistent complexes of faithful
actions, for every $r\ge3$ and $c\ge1$.
\end{theorem}
\begin{proof}
\emph{The minimum cover.}
Since each face lies in some $F(Z_i)$, we may choose
$Z_1,\ldots,Z_r$ giving a minimum cover. Set
\[
 R=\bigcap_{i=1}^r Z_i,\quad P=G/R,\quad H=BR/R,\quad
 D_i=\left(\bigcap_{\substack{1\le j\le r\\j\ne i}}Z_j\right)/R.
\]
By \eqref{feasible}, $m=[P:H]\ge2$ and $D_iH=P$ for all $i$.
The $D_i$ form an internal direct product $D$. Indeed
the other factors lie in $Z_i/R$, which meets $D_i$ trivially,
and all the factors are normal. For this direct product
argument see also \cite[Lemma~5.1]{LiTop}.
From $D_iH=DH=P$ we obtain
$|D_i|=m|D_i\cap H|$ and $|D|=m|D\cap H|$. In particular
\begin{equation}\label{order}
 |B|=m^{r-1}\,|B\cap R|\,[P:D]\prod_{i=1}^r |D_i\cap H|.
\end{equation}
Indeed $|B|=|B\cap R||H|$ and $|H|=|P|/m$.
For $r\ge3$ we have $3^{r-1}\ge2^r$. Thus $m=2$, and the
strict bound on $|B|$ forces every other factor on the right
of \eqref{order} to equal one. In particular $B\cap R=1$,
$P=D$ and each $D_i$ has order two.

Use the $D_i$ as coordinate lines
and write $x_i:G\to\F_2$ for the coordinate characters.
Each $Z_i/R$ contains the other coordinate lines and
meets $D_i$ trivially, so $Z_i=\ker x_i$. The subgroup $H$ is the
even-sum hyperplane
because it contains none of the coordinate lines. Thus $B$ is
elementary abelian of the asserted rank.

\emph{All the other labels.}
A proper additional subgroup $Z$ in the given family
supplements $B$ by \eqref{feasible}. Therefore $G/Z$
is a nontrivial elementary abelian $2$-group. We cannot assume
$R\le Z$, since $R$ used only the chosen cover.

Take any nonzero character $\chi:G\to\F_2$ vanishing on $Z$.
It is nonzero on $B$ since $ZB=G$. As $B$ maps isomorphically
onto $H$, write $\chi|_B=\sum_{i\in I}x_i|_B$.
Replacing $I$ by its complement if needed, we have
$1\le |I|\le\lfloor r/2\rfloor\le r-2$. The subgroup $L=Z\cap\bigcap_{i\in I}Z_i$
satisfies $LB=G$ by minimality of $r$. The difference
$\chi-\sum_{i\in I}x_i$ vanishes on both $L$ and $B$, so
the equality holds on $G$. If $|I|\ge2$, the complementary
index set also has size at most $r-2$. Applying the same
argument to it gives $\sum_i x_i=0$ on $G$, a contradiction.
Thus every nonzero character of $G/Z$ lifts to a coordinate
character. Two such distinct lifts are impossible because
their sum would also have to be a coordinate character.
Consequently $G/Z$ has order two and $Z=Z_i$ for some $i$.
A label $Z=G$ contributes just the empty face.

\emph{All the vertices.}
Write $A=[G,G]G^2$, where $G^2$ is generated by the squares.
The quotient $T=G/A$ is the largest elementary abelian
$2$-quotient of $G$. We have $A\le R$ since $G/R$ is such
a quotient, so $B$ embeds in $T$. Moreover every normal
supplement $N$ contains $A$ because $G/N$ is an image of $B$.
The quotient correspondence thus identifies the minimal
normal supplements with the vector-space complements of $B$
in $T$.

Write $T=B\oplus C$, where $c=\dim C=\dim T-r+1\ge1$.
A complement is the graph of a linear map $f:C\to B$.
The $x_i$ descend to $T$. Define functionals on $C$ by
\[
          u_i(t)=x_i(f(t)+t),\qquad
          \eta=\left.(\textstyle\sum_i x_i)\right|_C .
\]
The sum $\sum_i x_i$ vanishes on $B$ but not on $T$, so
$\eta\ne0$ and $\sum_i u_i=\eta$.
Conversely, given such a tuple, subtract $x_i|_C$ in
each coordinate. This gives a linear map to $H$, and hence
a unique $f$ via $B\cong H$. The graph lies in $\ker x_i$
exactly when $u_i=0$. Identifying $C^*$ with $\F_2^c$ gives
\eqref{tuple}. The tuple with $\eta$ only at position $i$
belongs to $F_i$ alone. Thus the $F_i$ are precisely the
distinct facets, and the number of vertices is $2^{c(r-1)}$.

\emph{Topology.}
Every proper collection of the facets has nonempty
intersection. Assign nonzero entries on its indices and
use one unused coordinate to adjust the sum. A tuple with
all entries nonzero exists for odd $r$ by taking every
entry equal to $\eta$. For even $r$ and $c\ge2$, take
$v,\eta+v$ with $v$ distinct from $0,\eta$ and fill the remaining places
by equal pairs of nonzero vectors. Such a tuple is a cone
vertex. For $c=1$ and even $r$ there is no such tuple.
The facet nerve is then the boundary of the simplex on $r$
vertices.

\emph{Realization.}
Take $T=\F_2^r\oplus\F_2^{c-1}$ acting on $P=\F_3^r$
by the signs of the first $r$ coordinates. In $G=P\rtimes T$
take $B$ to be the even-sum hyperplane in the first summand.
The action on $G/B$ is faithful since $B$ acts faithfully on
$P$. All normal supplements contain $P$, so the minima
are $P\rtimes U$ for complements $U$ of $B$. Their coordinate
restrictions are exactly \eqref{tuple} by the graph argument
above, choosing a basis to match $\eta$. If some coordinate
character is nonzero on each $U$ in a family, each $U$ supplies
an inversion on that coordinate. Start a bracket there and
delete the extra initial occurrence as in Proposition~\ref{model}.
Otherwise under each projection to $\F_3\rtimes T$ some member
of the family has abelian image, so two occurrences of each kill every
ordering. The projections separate elements, so this gives exactly
the facets in \eqref{tuple}.
The single-position tuples force capacity $r$. The degree is
$2^c3^r$.
\end{proof}

\begin{proof}[Proof of Theorem B]
For $r\ge3$, Lemma~\ref{facets} and Theorem~\ref{rigidity}
force $c=1$, even $r$ and $|B|=2^{r-1}$ in the noncontractible
case below $2^r$. Taking supports gives the claimed isomorphism.
For $r=2$, $B=1$ would give $\M=\{G\}$ and capacity one or
infinity.

For even $r\ge2$ use the parity action of
\cite[proof of Theorem~4.1]{Li}. Take the $r$ coordinate characters on
$\F_2^r$ with sum $\lambda$. Proposition~\ref{model} gives
capacity $r$ and $|B|=2^{r-1}$. Every proper set of coordinates
is contained in some odd support, but the full set has even weight.
Thus $D$ is a simplex boundary and $E$ is full.
For odd $r\ge3$ apply Lemma~\ref{odd} to this model at $r-1$.
It suspends twice, taking $S^{r-3}$ to $S^{r-1}$, and multiplies $|B|$ by four to give $2^r$.
\end{proof}

\Needspace{23\baselineskip}
\subsection{Minimum degree within the classification}

For fixed $r$ the vertex count in \eqref{tuple} determines $c$.
We can therefore ask for the minimum degree for each of these
combinatorial types while retaining the stabilizer restriction.

\begin{corollary}\label{typedegree}
Fix $r\ge3$ and $c\ge1$. Among faithful transitive actions
with $|B|<2^r$ whose full persistent complex is isomorphic to
\eqref{tuple}, the minimum permutation degree is $2^c3^r$.
\end{corollary}
\begin{proof}
The construction in Theorem~\ref{rigidity} attains the bound.
Conversely the complex has capacity $r$, and its vertex count
and the proof of that theorem give
$|T|=2^{r-1+c}$ and $|B|=2^{r-1}$. Thus $2^c$ divides
$[G:B]$. We bound the odd part using a chief series of $G$,
as in the degree problem of \cite[Section~8]{Li}.

Recall that a chief factor $U/V$ is a minimal nontrivial
normal subgroup of $G/V$. For a noncentral chief factor $U/V$, let $Z=C_G(U/V)$ be
the kernel of the conjugation action. Then $F(Z)$ is
persistent. Indeed for $N\in F(Z)$ one has $[U,N]V=U$ by
minimal normality of $U/V$ in $G/V$. Iterating modulo $V$
shows that $[U,N_1,\ldots,N_k]V=U$ for every list from $F(Z)$.
Delete the initial $U$ as in Proposition~\ref{model}.
These faces cover $\M$. Otherwise some $N\in\M$ centralizes
every chief factor. Intersecting the chief series with $N$
gives a central series of $N$, contradicting persistence of
$\{N\}$ at finite capacity. Hence there are at least $r$ noncentral chief factors.

For each such factor, $F(Z)\ne\M$ since $r>1$. Hence
$ZB=G$ by \eqref{feasible}. The action on $U/V$ therefore
has the same orbits as the $2$-group $B$. Its only fixed
element is the identity, since the fixed subgroup is
$(U/V)\cap\mathrm{Z}(G/V)$ and the factor is noncentral and minimal
normal. All other orbits have even size. Each of these chief
factors thus has odd order at least three. Their orders
contribute at least $3^r$ to the odd part of $|G|$ and hence
of $[G:B]$.
\end{proof}

\begin{example}[Why the stabilizer restriction matters]\label{outside}
Take $V=\F_2^2$, $T=V^3\oplus\F_2^8$ and
$B=\{(v_1,v_2,v_3,0):\sum_i v_i=0\}$.
Let $G=\UT_3(\F_3)^3\rtimes T$, with the two basis
characters of each $V$ acting by the signs of
Proposition~\ref{model} on the corresponding block.
The last summand acts trivially, but $B$ acts faithfully
on the matrix group, so the coset action is faithful.

The minimal supplements are the inverse images of complements
of $B$ in $T$. Put $C=V\oplus\F_2^8$ and use the quotient
map $(v_1,v_2,v_3,w)\mapsto(\sum_i v_i,w)$.
A linear section is given by three linear maps $u_i:C\to V$ whose sum is
the projection onto $V$. A block is active on a section
exactly when its $u_i$ is nonzero. The argument in
Proposition~\ref{model} applies here. If a block is active
on all the selected sections, for each occurrence choose an
element in its section that inverts a first-row root in that
block. Conversely, an inactive section gives a direct product
of the matrix group with the section in the corresponding
block projection. This image is nilpotent of class two,
so three occurrences per section suffice if no block is common. Each projection retains all of $T$, so the
projections separate elements. Hence \eqref{tuple} holds with
$r=3$ and $c=\dim\operatorname{Hom}(C,V)=20$.
Here $|B|=16$ and
\[
                  [G:B]=2^{10}3^9<2^{20}3^3 .
\]
\end{example}

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\setlength{\bibsep}{3pt}

\end{document}